\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\hypersetup{pdftitle={Signed disk counts for Fano complete intersections},pdfauthor={Christopher D. Long}}
\title{Signed disk counts for Fano complete intersections}
\author{Christopher D. Long}
\date{15 December 2026\\[3pt]{\small Revised 17 December 2026}}
\begin{document}
\maketitle
\begin{abstract}
Let $X$ be a smooth projective complete intersection of degrees $d_i\ge 2$ with $r=N+1-\sum_i d_i\ge2$ in $\mathbb P^N$. We construct monotone tori indexed by assignments of the linear factors of a degeneration to $r$ base coordinates. We compute their signed disk potentials by separating the zeros before smoothing, comparing the boundary frames through each zero and proving compactness at fixed separation. For each nonzero eigenvalue of quantum multiplication by $c_1$, every constructed torus carries a complex local system that split-generates the corresponding monotone Fukaya summand. For $m$ quadrics the absolute coefficients distinguish at least $\sum_{a=0}^{m}p_{\le r}(a)$ tori up to symplectomorphism, where $p_{\le r}$ counts partitions into at most $r$ parts.
\end{abstract}

Let $X\subset\mathbb P^N$ be a smooth complete intersection of degrees $d_i\ge2$ for $1\le i\le m$, with $m\ge1$. Put
\[
        r=N+1-\sum_i d_i\ge2,\qquad n=N-m,\qquad D=\prod_i d_i^{d_i}.
\]
Use the restricted Fubini--Study form with ambient line area one. We use the monotone theory over $\mathbb C$ with the common disk area factor removed. Use $r$ variables $y_j$ with $\prod_j y_j=1$, and $d_i-1$ variables $x_{ia}$ per row, with $x_{i,d_i}=1$. Write $S_i=\sum_{a=1}^{d_i}x_{ia}$.

\begin{theorem}\label{mainci}
Choose any assignment $f(i,a)\in\{1,\ldots,r\}$ and set $a_{ij}=\#\{a:f(i,a)=j\}$. There is a framed monotone Lagrangian torus $L_f$ in $X$ with signed disk potential
\[
 \boxed{\displaystyle W_f=\sum_{j=1}^r y_j
          \prod_{i=1}^m\frac{S_i^{a_{ij}}}
          {\prod_{a:f(i,a)=j}x_{ia}}.}                         \tag{1}
\]
For each $j$, send each labelled factor with $f(i,a)=j$ to any one of the $d_i$ slots of its row. On the constructed smooth model these choices index all Maslov-two disks of type $j$ through any specified boundary output, modulo reparametrization fixing the mark. Each is regular with area $1/r$ and evaluation sign $+1$. The $r$ nonzero critical values are $rt$ with $t^r=D$. Each comes from one Morse point whose local system split-generates the corresponding monotone Fukaya summand in the sense of \cite{Smith}.
\end{theorem}

Putting all factors over $j=r$ recovers the classical projective complete-intersection Laurent polynomial \cite[Section 3]{CP}. For a single hypersurface this specialization is also the torus formula of Diogo--Tonkonog--Vianna--Wu \cite[Section 3.4, (3.12)]{DTVW}. The construction below varies the assignment of individual factors in every row. This gives an integer count for each assignment in arbitrary codimension. Two consequences are a common local model at all nonzero critical values and a partition lower bound for inequivalent tori in intersections of quadrics. For earlier work on two quadrics see \cite[Section 2]{NNU} and \cite[Example A.1]{BGM}. We give the explicit overlap in Section 12. The comparison in Section 11 uses the generation theorem of \cite{Smith}.

\paragraph{Scope.} The categorical application concerns the nonzero summands and the local matrix factorisation categories at the Morse points. There is no assertion about the zero summand, index one, or a global mirror equivalence. We give two proofs of compactness for the last smoothing. The analytic proof controls the zeros of every affine coordinate uniformly. The second uses compactness with a fixed ambient boundary condition.

\section{An intermediate family with a torus action}
Use homogeneous coordinates $Y_1,\dots,Y_r$ and $Z_{ia}$ for $1\le a\le d_i$. For small real $s\ge0$ take
\[
 X_s:\qquad \prod_a Z_{ia}=\prod_{a}\ell_{ia}(Y),\qquad
 \ell_{ia}=Y_{f(i,a)}-s\,c_{ia}Y_{f(i,a)+1},                   \tag{2}
\]
where subscripts of $Y$ are cyclic and the constants $c_{ia}$ are distinct and nonzero. The fibres can be singular. The equations have the expected codimension, for instance by using leading terms $\prod_a Z_{ia}$ in disjoint sets of variables, in lexicographic order with all $Z$ preceding $Y$. On the locus with all coordinates nonzero the family is smooth near the torus below by solving for the last $Z$ in each row.

Take the torus $L_0$ on $X_0$ with all homogeneous moduli equal. Choose a diagonal Fubini--Study metric with squared coordinate masses there
\[
       p_{ia}=\eta,\qquad p_j=1/r-\eta\sum_i a_{ij}
\]
for sufficiently small $\eta>0$. They are positive and sum to one. The torus lies in a diagonal projective moment torus, so it is isotropic. Its dimension is $n$, hence it is Lagrangian in the smooth locus of $X_0$. Angular coordinates for it are the phases of
\[
           Y_j/Y_r\quad(j<r),\qquad
           Z_{ia}/Y_{f(i,a)}\quad(a<d_i).                     \tag{3}
\]
Their coordinate frame defines the spin structure. These are independent circle variables since the last coordinate of each row is forced. In (1) use $y_j$ for the holonomy along the $j$th base circle for $j<r$ and $x_{ia}$ along the indicated row circles. The remaining symbols are dependent or fixed as above.

Transport on a short segment by the symplectic connection near the torus, using the ambient form on fibres. Denote the image by $L_s$. Transport continues along any sufficiently short deformation of (2) to general equations of the same degrees. Choose the lift of the real parameter velocity orthogonal to vertical tangents for the ambient form. The vertical restriction is symplectic. Compactness near the initial torus gives a uniform short flow, which preserves the vertical form by Cartan's formula. The phase maps (3) stay diffeomorphisms by $C^1$ proximity, and their frames are homotopic to the transported ones.

The first transport commutes with independent phase rotations of each row of $Z$ having product one. The row moment differences stay zero since their Hamiltonian fields are vertical and the velocity is horizontal. Thus $|Z_{ia}|$ is independent of $a$ for fixed $i$. The projection to $[Y]$ on $L_s$ has fibres precisely those compact row orbits. Its image $B_s$ is a smooth graph of log moduli over the $r-1$ base angles, converging smoothly to the equal-modulus torus. Indeed the rotations act transitively on the remaining phases in (3).

\section{Area and Maslov index}
For an ambient disk with boundary on any of these transported tori, let $b_j$ and $b_{ia}$ be relative hyperplane degrees for the corresponding coordinates $Y_j$ and $Z_{ia}$. In a lift over the disk they are boundary winding numbers. For the standard complex structure on projective space they count zeros of a holomorphic disk, with multiplicities. For every such relative class,
\[
  \sum_a b_{ia}=\sum_j a_{ij} b_j,\qquad
  \int\omega=\sum_j p_j b_j+\eta\sum_{i,a} b_{ia}
            =\frac1r\sum_j b_j.                               \tag{4}
\]
The ratio of the two sides of each central monomial equation has degree zero as a homogeneous rational function, is one on $L_0$, and stays nonzero on the transported boundary. Its winding stays zero, giving the first identity. For the second, at $L_0$ the unit Hopf connection in units of turns is the mass-weighted sum of the angular forms. Its curvature is the line-area-one form. Stokes gives the formula for disks there. The cylinder traced by transport of a boundary loop has zero area by horizontality and no coordinate intersections, proving (4) throughout. This also applies to ambient disks outside the complete intersection.

For disks in a smooth final fibre, or in the smooth locus of (2), we have
\[
                           \mu/2=\sum_j b_j.                   \tag{5}
\]
Indeed adjunction identifies the product of the $Y_j$ with an anticanonical section, using the ordered defining equations. On $X_0$ its reciprocal volume form on the dense torus is a constant times the wedge of logarithmic differentials of (3). In the chart $Y_r=1$ the residue calculation eliminates $Z_{i,d_i}$ with Jacobian $\prod_i\prod_{a<d_i} Z_{ia}$. Dividing by the product of the remaining $Y_j$ gives the asserted expression, since adding base logarithmic forms to the row differentials leaves the wedge unchanged. Its phase on the oriented frame is constant. The phase ratio between the anticanonical section and the determinant frame therefore has zero winding on every loop. This persists by continuous adjunction along the transported tori. Relative first Chern number in that determinant frame is half the Maslov index, proving (5).

Consequently the final torus is monotone. Every nonconstant integrable ambient disk on the transported boundary has area at least $1/r$ by (4). At that area exactly one $Y_j$ vanishes once, and all others are nonzero. Since $r\ge2$ the projection to the base is defined everywhere on that disk. We call $j$ its type. No ambient holomorphic sphere can have such small area.

\section{The projected disk}
Fix small $s>0$ before perturbing the equations. For type $j$ use $Y_k=1$ with $k\ne j$. In this chart $B_s$ is given by
\[
             \log|Y|=g_s(\arg Y),\qquad g_s\longrightarrow0
             \quad\text{in }C^\infty,
\]
omitting the constant coordinate. Put the boundary mark at $1$ and the unique zero at $0$. This fixes the disk automorphism group. Write
\[
             Y_l(z)= z^{[l=j]}\exp F_l(z),\quad l\ne k .
\]
Let $h$ be the real boundary part of $F$ and $c$ its mean imaginary part modulo $2\pi$. The circle Hilbert transform $H$, with multiplier $-i\,\operatorname{sgn}(q)$ at frequency $q$, gives
\[
              h(\phi)=g_s(\phi e_j+c+Hh(\phi)).                \tag{6}
\]
At fixed $c$, two solutions satisfy $\|h-h'\|_2\le\|Dg_s\|_\infty\|h-h'\|_2$ by Parseval. This proves global uniqueness for sufficiently small $s$. For existence, work in real periodic $H^4$. The composition is smooth by the Sobolev algebra property. The derivative of left minus right in $h$ is the identity at $s=0$, so the implicit function theorem gives solutions tending to zero uniformly with their first $c$ derivatives, using compactness of the phase torus. The boundary functions $h+i(c+Hh)$ extend holomorphically by Fourier series. They give disks close in $C^2$ to the basic coordinate disks. Boundary regularity gives smoothness. The output angle $c+(Hh)(0)$ is $C^1$ close to the identity and hence a diffeomorphism. Here $0$ denotes the angle of the marking.

At $s=0$ the real Cauchy--Riemann problem has one rotating boundary line and $r-2$ constant lines. Its scalar kernel dimensions are three and one, respectively, by Fourier expansion, equal to the Fredholm indices. It is regular and the normalized marked evaluation is a diffeomorphism. The same holds for small $s$ by openness of surjectivity on the compact family. The sliced kernel has dimension $r-1$ by the index, and differentiating the explicit output parametrization gives a right inverse to its evaluation. Only a totally real condition on the projected torus is used.

On a projected disk the affine functions $\ell_{ia}$ have one simple zero if $f(i,a)=j$, and none otherwise, by the argument principle on the boundary where the first term dominates. For type $j$ all the vanishing factors use the same second coordinate $Y_{j+1}$, which is zero-free. Distinct $c_{ia}$ thus make all their zeros distinct.

\section{Lifting a projected disk}
Fix $s>0$ small and a type $j$. Make one choice $\sigma$ which assigns each factor vanishing on that disk to one of the $d_i$ coordinates of its row $i$. These choices are independent, since the zeros are simple and distinct. For bookkeeping assign every nonvanishing factor to the last coordinate of its row. This latter convention makes no extra choices in the count. In the chart $Y_k=1$ put
\[
  P_{ia}(Y)=\prod_{b:\ \sigma_i(b)=a}\ell_{ib}(Y),
  \qquad Z_{ia}=P_{ia}(Y)U_{ia},\qquad \prod_a U_{ia}=1 .       \tag{7}
\]
Here $b$ ranges over all factor labels of row $i$ and the empty product is one. On any lift every zero belongs to exactly one coordinate of its row, with multiplicity one. Division on the source with removable singularities gives holomorphic units $U_{ia}$ for its choice $\sigma$.

Conversely write $\theta$ for the independent base angles in this chart. For $a<d_i$ define real functions on the base boundary torus by
\[
 K_{ia}(\theta)=
       \frac{1}{d_i}\sum_b\log|\ell_{ib}(Y)|-\log|P_{ia}(Y)|,
             \qquad Y\in B_s .
\]
They are smooth because the factors never vanish there. The boundary equations are precisely $\log|U_{ia}|=K_{ia}(\theta)$, with phases free. Indeed the product equations force the prescribed equal moduli, and the row orbits fill the fibres of $L_s\to B_s$. The harmonic extension of $K_{ia}$ along the projected disk and a harmonic conjugate give the logarithm of a unique unit after fixing its phase at $1$. A solution with the same boundary modulus and phase differs by a unit of modulus one on the boundary and hence is identical, by applying the maximum principle also to its inverse. The product determines the last unit with the correct modulus and phase.

Each output in $L_s$ therefore gives exactly one marked disk for each $\sigma$. The formulas are smooth in the output, locally choosing logarithms. The labelled factors distinguish assignments even when the corresponding boundary homology classes agree. This is global over $L_s$, since each factor has only one zero and its label never changes. In particular, the union for each $\sigma$ is compact after normalization. We next check these are regular, positively oriented copies of the torus.

\section{Charts through zeros and the real boundary frame}
\begin{lemma}\label{chart}
For fixed $\sigma$, (7) is a holomorphic change of target coordinates near the entire disk, including its zeros. In these coordinates the inherited boundary frame differs from the angular frame of the graph of $(g_s,K)$ by a block shear and a constant change of basis.
\end{lemma}
\begin{proof}
For each row choose an omitted index $b$ and restrict to where $P_{ia}Z_{ia}\ne0$ for $a\ne b$. On this open set the equation solves for $Z_{ib}$ since the derivative in that direction is $\prod_{a\ne b}Z_{ia}\ne0$. Set
\[
 U_{ia}=Z_{ia}/P_{ia}\quad(a\ne b),\qquad
 U_{ib}=\prod_{a\ne b}\frac{P_{ia}}{Z_{ia}}.
\]
These are holomorphic, nonzero and inverse to (7), even on $P_{ib}=0$. They agree on overlaps by the product identity. Choose the omitted index row by row. The resulting open sets cover the disk since at a zero just its assigned slot vanishes. They give one change of coordinates there, with $U_{i,d_i}$ always removable as a variable by the product rule. A chart with a different omitted index does not change the ordering of the final independent $U$ coordinates.

For an explicit Jacobian check, hold $Y$ fixed and take the differentials of the $Z_{ia}$ for $a\ne b$ in increasing order against the independent logarithmic $U$ differentials. The determinant is
\[
                     (-1)^{d_i-b}\prod_{a\ne b}Z_{ia}.
\]
This is a unit on the indicated set. In the residue chart its product cancels the row derivative, with the same permutation sign for moving the omitted slot to the end. In particular the winding of $P_{ib}$ is never used as a change of complex frame over the disk.

Let $\alpha,\beta$ be the phases in (3) and let $\psi$ be the independent $U$ phases. Then $\theta=A\alpha$ for a fixed integral unimodular $A$ and
\[
 \psi_{ia}=\beta_{ia}+\arg(Y_{f(i,a)}/Y_k)-\arg P_{ia}(Y).
\]
The affine representatives here have $Y_k=1$. The added angles may wind. Their differentials give single-valued real functions as entries of a matrix $C(\alpha)$. The frame comparison is
$\left(\begin{smallmatrix} A&0\\ C&I\end{smallmatrix}\right)$.
Replacing $C$ by $\tau C$, $0\le\tau\le1$, contracts its variable part. This is a homotopy of frames, with no need for single-valued real lifts of those angles.
\end{proof}

\section{Regularity and oriented evaluation}\label{oriented}
Use the variables of Lemma~\ref{chart} in the product coordinate space. Consider the path of boundary tori
\[
           \log|Y|=g_s(\theta),\qquad
           \log|U|=\tau K(\theta),\qquad 0\le\tau\le1,         \tag{8}
\]
using only the independent variables. The boundary frames are angular derivatives in $(\theta,\psi)$. In logarithmic tangent coordinates their complex matrices have diagonal blocks $Dg_s+iI$ and $iI$, and lower block $\tau DK$. The first block is invertible since $\|Dg_s\|<1$. Thus all boundary conditions are totally real, regardless of the size of $DK$. Keep the base disk fixed and solve for the vertical units by harmonic extension for every $\tau$. The path starts at the geometric problem for $\tau=1$. For other values it is just a deformation of framed disk problems in this product space.

\begin{lemma}\label{reg}
The linearization is onto all along (8). With the mark at $1$ and $Y_j(0)=0$, its kernel maps isomorphically by evaluation to the boundary tangent space.
\end{lemma}
\begin{proof}
Use $W^{2,p}$ sections, $p>2$, and $W^{1,p}$ right hand sides. Projection to the base is independent of $U$. The base problem from Section 3 is regular. For a prescribed base variation with boundary angle variation $\dot\theta$, the vertical logarithmic variation $\xi=\dot U/U$ satisfies
\[
         \bar\partial\xi=\text{prescribed data},\qquad
         \operatorname{Re}\xi|_{\partial\mathbb D}
                          =\tau DK(\theta)\dot\theta.
\]
Division by $U$ acts by a holomorphic unit on the whole disk. Extend the specified real trace by the Sobolev trace theorem and subtract it. The resulting operator with imaginary boundary line is onto, with imaginary constants as kernel, by the scalar disk calculation. This proves surjectivity. The parametrized index is $n+2$ by the base calculation and the $n-(r-1)$ vertical constant lines. The marked unparametrized index is $n+2+1-3=n$.

The group fixing the mark has real dimension two and acts freely and transitively on choices of the interior zero. Its derivative in the zero constraint is invertible since that zero is simple. Thus normalization slices off precisely these two directions. In the sliced kernel one first prescribes the base output by Section 3, then adjusts the independent imaginary constants to prescribe the remaining angles uniquely. This proves the assertion.
\end{proof}

\subsection*{The sign calculation}
We use the oriented one-boundary-marked evaluation convention of \cite[Theorem 11.1(3)]{FOOO}. The spin structure is induced by the frame (3), with zero background class. For regular disks the comparison uses the determinant line of the real Cauchy--Riemann operator, the tangent line of the marking and the inverse determinant of the domain automorphism Lie algebra. Keep these factors in the same convention throughout. The slice is used to test invertibility. We never declare its parameter coordinates to be positively oriented.

The determinant-line orientation varies continuously in a family of oriented, framed totally real boundary problems. This is the disk case of \cite[Proposition 4.1.1 and its proof]{WW}. The construction uses a stable boundary trivialization and is natural under bundle isomorphism extending across the disk. The change in Lemma~\ref{chart} is such an isomorphism. Its real boundary shear is homotopic to the identity after removing the constant basis matrix. One may keep the constant matrix on the frame for the entire deformation. At the toric endpoint a negative determinant reverses the orientations of both moduli and output, by the proof of \cite[Theorem 11.1(3)]{FOOO}. This also handles a permutation used to place the rotating coordinate first.

By Lemma~\ref{reg} the evaluation derivative stays invertible down to $\tau=0$. The units are then constant. Keep them constant while returning the base graphs to $g_0=0$ along the small path of Section 3. The base result preserves regularity and evaluation invertibility on this path. The endpoint is the usual disk with one rotating coordinate and all others constant, with the angular frame. It is the local model of a basic disk on the Clifford torus of $\mathbb P^n$. Its marked evaluation has sign $+1$ by the cited orientation calculation. Thus every assignment has sign $+1$. In particular no orientation comparison is made across a collision of zeros at $s=0$.

\section{A second deformation to a smooth fibre}\label{smooth}
Let $F_{s,i}$ denote left minus right in (2). Choose homogeneous $G_i$ of the same degrees defining a smooth complete intersection and use
\[
             F_{s,\delta,i}=(1-\delta)F_{s,i}+\delta G_i .
\]
Write $X_{s,\delta}$ and $L_{s,\delta}$ for the fibre and transported torus. Use the first transport in $s$ followed by the second in $\delta$. The tori are smooth in both small parameters. For fixed $s$ the bad set in the pencil is algebraic and misses $\delta=1$, hence is finite. Thus $X_{s,\delta}$ is smooth for $0<|\delta|<\delta_0(s)$ with a possibly $s$-dependent threshold.

\subsection*{Local persistence with output fixed}
At fixed $s>0$ the finite union of normalized disks at $\delta=0$ has compact image in the smooth locus of $X_s$. The row derivatives in Lemma~\ref{chart} give full vertical rank there. On a neighborhood of this compact image the family is a submersion and short horizontal flow identifies the targets, carrying the tori by construction. In this identification the complex structures vary smoothly. Work in a neighborhood of one disk in the Banach manifold of $W^{2,p}$ maps with the fixed totally real boundary, $p>2$. Fix the mark at $1$. Append to the Cauchy--Riemann section the two real constraints $(Y_j/Y_k)(0)=0$ in the moving target and evaluation at $1$ in local torus coordinates. The linearization with respect to the map is an isomorphism. In fact surjectivity of the differential operator is Lemma~\ref{reg}. On its kernel, infinitesimal automorphisms fixing $1$ freely prescribe the zero constraint, and the remaining kernel maps isomorphically to the output. Elliptic regularity recovers smooth disks. The implicit function theorem gives local continuation with parameters $\delta$ and output. The continued disks have the same windings, regularity and signs.

\section{Direct compactness in affine coordinates}\label{compact}
We prove an estimate to exclude any disks missed by continuation. We need only the integrable structures of the pencil. A separate proof using stable maps appears below.

\begin{lemma}\label{annulus}
Uniformly for sufficiently small $s,\delta$, every normalized disk of area $1/r$ in $X_{s,\delta}$ with boundary on $L_{s,\delta}$ lies in $Y_k=1$ for $k\ne j$, has all affine coordinates bounded by two, and has no coordinate zero on $1/2\le |z|\le1$.
\end{lemma}
\begin{proof}
By (4) there is exactly one simple base zero, put at $0$, in coordinate $j$. All affine moduli on the boundary are between $1/2$ and $2$ by closeness to $L_0$. The maximum principle gives the upper bounds. Applying it to reciprocals gives $|Y_l|\ge1/2$ for $l\ne j$ and $|Y_j|\ge |z|/2$, using $Y_j/z$. On the annulus each $\ell_{ia}$ therefore has modulus at least $1/8$ for small $s$. There the deformed equation gives
\[
 \left|\prod_a Z_{ia}\right|
    \ \ge\ 8^{-d_i}-\left|\frac{\delta}{1-\delta}\right|
                         M_i>0
\]
where $M_i=\max\{|G_i(w)|:\|w\|_\infty\le2\}$ and $\delta$ is sufficiently small. This proves the claim.
\end{proof}

\begin{proposition}\label{compactdirect}
For sufficiently small fixed $s>0$ and $\delta_\nu\to0$, any sequence of normalized disks of area $1/r$ has a subsequence converging in $C^2$ up to the boundary to a normalized disk in the classified families at $s$.
\end{proposition}
\begin{proof}
Pass to a common type $j$ and take $Y_k=1$. List the $N$ affine coordinates as $w$. Use the index subset $I$ consisting of $Y_l$ for $l\ne k$ and $Z_{ia}$ for $a<d_i$. Their phases are an integral change of (3), hence give angular coordinates on the transported torus. Let
\[
              \log|w|=G_{s,\delta}^{\rm bd}(\arg w_I)
\]
on that torus. This smooth map has $N$ outputs and $n$ inputs and tends to zero in every fixed $C^q$ norm. Only this necessary condition on boundary moduli is used for the estimate.

By (4), $\sum_a b_{ia}=a_{ij}$, so coordinate zero counts are bounded. Take constant counts along a subsequence. Write $w_b=B_b\exp H_b^*$, where $B_b$ is the product of $(z-\xi)/(1-\bar\xi z)$ over the zeros of $w_b$ with multiplicities. The logarithms exist on the disk after division. Lemma~\ref{annulus} places all zero parameters in a fixed compact interior disk. Order them arbitrarily and pass to a convergent subsequence, allowing repetitions. Let $h=\operatorname{Re}H^*$ on the boundary, and take the vector $c$ of mean imaginary parts modulo $2\pi$. The boundary equation is
\[
        h=G_{s,\delta}^{\rm bd}\big(\arg B_I+c_I+(Hh)_I\big).    \tag{9}
\]
All angles are interpreted on the torus. No periodic lift of $\arg B_I$ is needed.

For fixed zero parameters and $c$ the Lipschitz constant on $L^2$ is at most $\|DG_{s,\delta}^{\rm bd}\|_\infty<1$ by the same estimate as (6). In $H^4$ the equation is smooth in the unknown and parameters, since on the circle the Blaschke products depend smoothly on the ordered zeros, including at repetitions. At $(s,\delta)=(0,0)$ the solution is zero with identity linearization of left minus right for every parameter. A finite cover of the compact sets of zero parameters and phases gives small solutions depending continuously in $H^4$ on all parameters for a uniform small range of $s,\delta$. There are only finitely many count patterns. Uniqueness in $L^2$ identifies these solutions with the boundary data of every actual disk.

Passing to a subsequence of phases and choosing converging lifts gives convergence of $h+i(c+Hh)$ in $H^4$. Its holomorphic extension converges in $C^2$ on the closed disk, for instance by Cauchy--Schwarz on the nonnegative Fourier coefficients weighted by $(1+q^2)^2$. Reintroducing the Blaschke factors gives the asserted convergence. In the chart $Y_k=1$ the base zero of $Y_j$ is exactly at the origin for each member of the sequence. All other base Blaschke products are empty. The limit satisfies the actual equations and boundary condition by closedness, including the phase conditions omitted from (9). Its $Y_j$ is $z$ times a unit, and the other $Y_l$ are units. Thus it is a disk of type $j$ at fixed $s>0$, and the classification applies. This completes the proof.
\end{proof}

\subsection*{A separate proof by ambient compactness}
The small torus lacks the full dimension for a totally real boundary problem in $\mathbb P^N$. To remedy this, extend each transport along the torus to an ambient Hamiltonian isotopy. For the velocity $V$, the covector $-\iota_V\omega$ kills the tangent space of the moving torus by horizontality. Prescribe Hamiltonian value zero and this first derivative there, using $\iota_{X_H}\omega=-dH$. Linear extension in a smooth family of normal tubular coordinates and a cutoff realize these jets. Let $\Phi_\delta$ be the composite of both ambient flows, with $s$ fixed. Then $\Phi_\delta(L_0)=L_{s,\delta}$ and $\Phi_\delta\to\Phi_0$ smoothly, where $\Phi_0$ includes the entire first transport.

Pull the disks back by $\Phi_\delta^{-1}$. Their boundaries are in $L_0$, hence in the fixed full projective moment torus $K$ of equal coordinate moduli. This is Lagrangian for the diagonal form and maximally totally real for the compatible structures $\Phi_\delta^*J_{\rm std}$. Apply \cite[Theorem 1.1 and Sections 4.1--4.3]{FZ}. After pushing forward by $\Phi_0$, the limit has area $1/r$ and lies in $X_s$ by convergence and closedness. On each disk component convergence away from nodes puts the boundary in the \emph{smaller} torus $L_s$. Continuity includes nodal points. This last observation is essential before applying (4).

A nonconstant sphere costs at least one, so even a collapsed boundary cannot give a sphere-only limit. By (4) every positive disk costs at least $1/r$ regardless of possible singular contacts. Thus there is exactly one positive disk. A tree of only constant spheres has an unstable leaf. After these are excluded, constant disk branches admit a leaf with only one boundary node and at most one mark, again unstable. The single disk thus converges smoothly up to reparametrization. The marked point and simple base zero fix the parametrization continuously, giving the same compactness conclusion.

\section{Completing continuation and computing the weights}
Choose the small parameter range of Section~\ref{compact} and then fix $s>0$. We use the estimates only for the final deformation with this fixed $s$. The classified families are a finite disjoint union of compact copies of $L_s$. In particular each normalized disk has a unique label. Identify all outputs by transport.

Here are details of uniformity. The combined map from normalized solutions to $(\delta,\text{output})$ is locally a diffeomorphism at every central solution, by the fixed-output argument. Around any one central output, take disjoint such neighborhoods for its finite preimage. After shrinking the output neighborhood and parameter interval, there are no further disks over that neighborhood. Otherwise a sequence with $\delta\to0$ and outputs tending to the chosen output would converge by Proposition~\ref{compactdirect} to a central solution outside those neighborhoods. The $C^2$ convergence implies the $W^{2,p}$ convergence needed here, in the local identifications since the limit disk lies in the smooth locus. Compactness of the output torus gives a uniform interval. One may also take disjoint open neighborhoods of the finite compact labelled families before making these choices, so the labels continue globally and each sheet evaluates diffeomorphically. No uniform separation as $s\to0$ is used.

On the smooth fixed fibre a positive disk for a compatible structure costs at least $1/r$ by (4)--(5) and orientability. A positive sphere costs at least one. At this energy there is no bubbling, and the compact regular evaluations therefore compute the signed monotone potential. Equivalently the same degrees persist for sufficiently small generic perturbations by ordinary compactness on that smooth fibre. The smooth locus of equation tuples is path connected, being a nonempty Zariski open in a complex vector space. Transport in the smooth projective family, then Moser along the convex segment of diagonal and standard Kähler forms, gives the claimed torus for every $X$ of the specified type.

For a type $j$ disk let $n_{ia}$ be the number of zeros sent to slot $a$ in row $i$. Its boundary monomial from (3) is
\[
                  y_j\prod_{i,a} x_{ia}^{n_{ia}-[f(i,a)=j]} .
\]
Indeed the base windings are $b_l-b_r$ for $l<r$, so $y_r=(\prod_{l<r}y_l)^{-1}$. The vertical windings are $b_{ia}-b_{f(i,a)}$ for $a<d_i$. These are unchanged on continuation. Each row has $a_{ij}$ distinct labelled zeros, and the sign calculation assigns $+1$ to each choice. The multinomial theorem proves (1), including the integer coefficients for coincident boundary classes.

\section{A common chart for the nonzero critical points}
Write $A_j$ for the coefficient of $y_j$ in (1). For all assignments,
\[
                \prod_j A_j=P(x):=\prod_i
                  \frac{S_i^{d_i}}{\prod_a x_{ia}}.            \tag{10}
\]
On $\prod_i S_i\ne0$ the change $u_j=y_j A_j$ for $j<r$, leaving $x$ fixed, is biregular with inverse division. In these coordinates
\[
               W_f=u_1+\cdots+u_{r-1}
                      +\frac{P(x)}{u_1\cdots u_{r-1}}.         \tag{11}
\]
The logarithmic volume is preserved by triangularity. This identifies the mirror germs for different assignments. It does not assert a geometric mutation between the constructed tori.

At any critical point the $y$ equations force all $y_j A_j$ to be equal, say to $t$. Nonzero value forces $t\ne0$, so (11) applies. Logarithmic $x$ derivatives now require $d_i x_{ia}/S_i=1$ for $a<d_i$. Since the last variable is one, this gives every $x_{ia}=1$. Thus $t^r=D$, and each root gives exactly one point, of value $rt$. Its logarithmic Hessian in the coordinates (11) is block diagonal, with blocks
\[
          t(I_{r-1}+\mathbf1\mathbf1^T),\qquad
          t(I_{d_i-1}-\mathbf1\mathbf1^T/d_i)\quad(1\le i\le m).
\]
Its determinant is $r t^n/\prod_i d_i$, nonzero.

\subsection*{An example of the nonzero points}
For two quadrics in $\mathbb P^5$ take both rows concentrated on the second coordinate. With $y_1=y$, $x_{11}=x$, $x_{21}=z$ we get
\[
                  W=y+\frac{(1+x)^2(1+z)^2}{yxz}.
\]
The points are $(y,x,z)=(\pm4,1,1)$, with values $\pm8$. The Hessian determinants are $\pm32$. Although the potential differs when factors are split, the change of coordinates to (11) still identifies the nonzero germs.

\section{The categorical implication}
We give the argument separately to specify its inputs. We work over $\mathbb C$ in the untwisted monotone category, with Novikov weights specialized to one. Use the canonical $\mathbb Z/2$ grading, oriented tori with their framing spin structures, and rank-one $\mathbb C^\times$ local systems. As in \cite[Remark 1.8 and Section 2]{Smith}, we take the split-closed pretriangulated envelope. The dimension is $n=r-1+\sum_i(d_i-1)\ge2$. Smooth projective complete intersections in this range are simply connected by the Lefschetz hyperplane theorem. Thus the fundamental-group hypothesis of \cite[Remark 1.8(iii)]{Smith} holds for all objects. The minimal Maslov number of our torus is two by (5) and existence. The positive basic disk convention agrees with the Clifford normalization in \cite[Example 1.4]{Smith}. The proof of Section~\ref{oriented} compares directly to that model in the same dimension.

For $n\ge3$, \cite[Lemmas 7.3 and 7.5, Corollary 7.7]{SS} gives vanishing of quantum multiplication by $c_1$ on the primitive part and identifies the ambient ring with
\[
                  \mathbb C[H]/(H^{n+1-r}(H^r-D)),
                   \qquad c_1=rH .
\]
Here $H$ is the hyperplane class. The nonzero roots are simple. Section 7.2 of that reference assumes $n\ge3$, so we treat $n=2$ directly. The dimension equation forces a single quadric in $\mathbb P^3$, with $r=2$. Under its identification with $\mathbb P^1\times\mathbb P^1$, both rulings have area one. Its quantum ring at one is
$\mathbb C[h_1,h_2]/(h_1^2-1,h_2^2-1)$ by the product formula, and $c_1=2(h_1+h_2)$. Equivalently, $h_i\star h_i=1$ follows by counting the unique ruling through a point with two prescribed distinct projections on the varying factor. For the mixed product neither ruling meets the two incidence conditions through a generic point, so $h_1\star h_2$ is the ordinary point class. Thus the values $4,-4$ occur once each and zero occurs twice. In all cases each nonzero generalized eigenspace is one-dimensional.

For a Morse point of value $\lambda=rt$, \cite[Theorem 3.6, Corollary 3.10 and the discussion following Theorem A]{Smith} supplies an idempotent factor of quantum cohomology isomorphic to the local Jacobian algebra, with $c_1$ mapping to the class of the potential. Here that algebra is $\mathbb C$ and the class is $\lambda$. This factor exhausts the corresponding generalized eigenspace by the calculation above. The critical local system therefore split-generates the entire summand at $\lambda$, with local model the matrix factorisations of the completed potential minus $\lambda$ at the point. This finishes Theorem~\ref{mainci}. The comparison for different choices of $f$ uses simplicity at nonzero values only.

\section{Distinguishing tori that have the same periods}
Consider the constant term in all independent holonomy variables. For nonnegative $p$ it vanishes unless $p=rh$, since zero $y$ exponent requires selecting each summand equally often. Equation (10) then gives
\[
          \operatorname{CT}(W_f^{rh})
             =\frac{(rh)!}{(h!)^r}\prod_i\frac{(d_i h)!}{(h!)^{d_i}}.
\]
The entire sequence is independent of the assignment. In contrast, the support size is
\[
          \#\operatorname{supp}(W_f)
             =\sum_j\prod_i \binom{a_{ij}+d_i-1}{d_i-1}.
\]
Indeed the projected base exponents of the summands are distinct, and within a row the first $d_i-1$ occupations determine the last one. Moreover the multiset of absolute coefficients is invariant under ambient symplectomorphism of the tori. Transporting the torus and its orientation and spin data preserves the counts up to an integral change of basis. A change of spin by $\epsilon$ multiplies every contribution with boundary $w$ by the same $(-1)^{\epsilon(w)}$, since the background class is zero \cite[p.~556]{Platonic}. Reversing orientation with a reflected frame reverses both evaluation orientations. Thus the absolute multiset is unchanged even if several classes share a boundary. Compare \cite[Section 3.2]{DTVW}.

\begin{corollary}
Every smooth intersection of two quadrics in $\mathbb P^5$ contains at least four pairwise symplectomorphically inequivalent monotone tori, each supplying both nonzero summands.
\end{corollary}
\begin{proof}
Here $r=2$. The entries in a row record how often the two base coordinates are used. Expanding (1) gives the following coefficient frequencies.
\begin{center}
\begin{tabular}{@{}llrrrr@{}}
\toprule
First row & Second row & Support & $|c|=1$ & $|c|=2$ & $|c|=4$\\
\midrule
$(2,0)$ & $(2,0)$ &10&5&4&1\\
$(2,0)$ & $(0,2)$ &6&4&2&0\\
$(2,0)$ & $(1,1)$ &8&6&2&0\\
$(1,1)$ & $(1,1)$ &8&8&0&0\\
\bottomrule
\end{tabular}
\end{center}
All four multisets differ. The two nonzero critical values are $\pm8$.
\end{proof}

\paragraph{Comparison with the octahedral degeneration.}
For the last row of the table, put $y_1=y$ and call the row variables $x,z$, choosing both first slots over the first base coordinate. In the variables $u=1/y$, $v=z/y$, $w=x$, the potential becomes
\[
 (1+x)(1+z)\big(y/(xz)+1/y\big)
   =(u+v)(1+w)+(u^{-1}+v^{-1})(1+w^{-1}).
\]
This is the eight-term potential in \cite[Section 2]{NNU} at unit weights, with an invertible monomial substitution. The split central equations say that three pairwise products are equal, as in \cite[Example A.1]{BGM}. We count this example among the four. Equality of potentials alone gives no identification of the corresponding embeddings.

\section{A partition bound for intersections of quadrics}
Write $p_{\le r}(a)$ for the number of partitions of $a$ into at most $r$ parts, with $p_{\le r}(0)=1$.

\begin{corollary}
A smooth intersection of $m$ quadrics in $\mathbb P^{2m+r-1}$ with $r\ge2$ contains at least
\[
                          \sum_{a=0}^m p_{\le r}(a)
\]
monotone tori inequivalent under symplectomorphisms. Each supplies all nonzero summands.
\end{corollary}
\begin{proof}
Take a partition $b_1\ge\cdots\ge b_r\ge0$ of $a\le m$. Concentrate $b_j$ rows entirely at $j$ and split the remaining $s=m-a$ rows between coordinates one and two, one factor each. Record the number of terms of absolute coefficient $2^k$ as the coefficient of $z^k$ in a histogram polynomial $F$. For each concentrated row at $j$, the three coefficients in summand $j$ are $1,2,1$. A split row contributes two unit coefficients in each of summands one and two. All rows have independent variables, and the base exponents separate summands. Thus
\[
                F(z)=\sum_{j=1}^r w_j(2+z)^{b_j},\qquad
          w_1=w_2=2^s,\quad w_j=1\ \ (j>2).
\]
Evaluate at $-1$ to recover $s$ from $2^{s+1}+r-2$. Now the coefficient of $u^k$ in $F(u-2)$ is the sum of weights at parts of size $k$. Summing these coefficients over $k\ge h$ gives an initial partial sum of the known positive weights, since the parts are ordered. This recovers the number of parts at least $h$ for each $h$, hence every part. Distinct choices give distinct invariants.
\end{proof}
For $r=2$ the bound simplifies to $\lfloor(m+2)^2/4\rfloor$, by summing $\lfloor a/2\rfloor+1$. Some values are
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & $m=1$ & $2$ & $3$ & $4$ & $8$ & $12$\\
\midrule
$r=2$ &2&4&6&9&25&49\\
$r=3$ &2&4&7&11&41&102\\
$r=4$ &2&4&7&12&53&155\\
$r=6$ &2&4&7&12&64&227\\
\bottomrule
\end{tabular}
\end{center}
These are lower bounds for this construction. No classification or optimality assertion is intended.

\section{Audit notes and comparisons}
\par\smallskip\noindent\textbf{Why two deformations?} At $s=0$, assigning coincident zeros independently is unjustified. First separate them with (2), keeping the phase action. For fixed $s>0$ all disks used in the count then avoid the singular locus. Only then perturb to a smooth projective complete intersection. In the local equation $AB=(z-s)(z+s)+\epsilon$, setting $\epsilon=s^2$ merges the roots. The lift $A=B=z$ then hits the singular origin. This is a local warning about simultaneous limits. The proof only requires persistence for sufficiently small $\delta$ depending on $s$.

\par\smallskip\noindent\textbf{Why the signs agree.} A quotient by a vanishing function is dangerous in the linearized problem. Lemma~\ref{chart} uses the row equation and the other units to obtain a genuine local inverse. The spin comparison is a shear of frames. Counting assignments as positive before this comparison would leave an orientation gap.

\par\smallskip\noindent\textbf{What can fail.} The proof needs $r\ge2$ both to choose a second base coordinate and to exclude projective spheres by area. For $r=1$ the argument gives no formula. The index-one hypersurface formula in \cite[(3.13)]{DTVW} contains a constant correction. The common open chart in (11) can also omit critical points at zero. In the last row of the coefficient table in Section 12, writing $x,z$ for the two row variables, the potential is $(1+x)(1+z)(y/(xz)+1/y)$ for a suitable assignment. The entire locus $x=z=-1$ is critical at value zero.

\par\smallskip\noindent\textbf{Comparisons.} For one quadric concentrated on a single coordinate the factor is $x+2+x^{-1}$, as in the quadric calculations of \cite{Kim}. For a three-dimensional quadric split between two coordinates, (1) gives
\[
                  a(1+1/x)+b(1+x)+1/(ab).
\]
Setting $x_1=a$, $x_2=bx$, $x_3=ab$ yields the five terms of Brendel--Piccirilli \cite[Theorem B]{BP}. This is a unimodular change. Equality of potentials does not identify the underlying torus embeddings.

\par\smallskip\noindent\textbf{Reproducibility and status.} As a check we used exact arithmetic to enumerate assignments of labelled zeros and check the multinomial expansion, coefficient multisets, selected periods and logarithmic Hessians. We tested 541 distributions and checked the first two positive period coefficients by convolution in 138 of them. We also checked the partition invariant for $2\le r\le6$ and $1\le m\le12$. Those checks test the algebra. These computations do not establish smoothness, compactness, orientations or transversality.

\paragraph{Use of AI.} AI generated the manuscript text and assisted substantially with the mathematical arguments, literature search and computational checks. No human verification of the proofs is claimed.

\begingroup\small\raggedright

\endgroup
\end{document}